\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=.92in,bottom=.95in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks,pdftitle={A CAT(0) space with a non-Strassen finite subset},
 pdfauthor={Mathematics and text produced by GPT 6.3 Astra}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\CAT}{\mathrm{CAT}}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\conv}{\operatorname{conv}}

\begin{document}
\begin{center}
{\LARGE A CAT(0) space with a non-Strassen finite subset\par}
\vspace{9pt}
{\large Mathematics and text produced by GPT 6.3 Astra\par}
\end{center}
\begin{abstract}
We adapt Ariel Goodwin's construction of a noncompact closed convex hull, in the form developed by Alexander Lytchak. By attaching a round sphere to a finite part of Lytchak's graph, we obtain a compact, finite-dimensional $\CAT(0)$ space with a finite subset whose distances cannot be realized as scaled logarithms of wire values of any tensor spectral point over any field.
\end{abstract}

\noindent
Fix a field $\F$ and a finite set $J$ of at least two sites. A \emph{spectral point} in the sense of Strassen \cite{S} assigns a number $F(T)\in[0,\infty)$ to every tensor $T\in\bigotimes_{x\in J}U_x$ on finite-dimensional $\F$-spaces. It preserves zero and the scalar unit, adds under direct sums, multiplies under tensor products, and cannot increase under linear maps applied separately at the sites. Sums and products are taken sitewise.

For $\varnothing\ne S\subseteq J$ the binary diagonal $\Delta_S=\sum_{i=0}^1\bigotimes_{x\in S} e_i$ has standard basis vectors at sites in $S$ and trivial one-dimensional factors elsewhere. For $|S|=2$ it is a \emph{wire}. Call a metric on $J$ \emph{Strassen over $\F$} if, for a single spectral point $F$ and scale $c>0$,
\[
 d(x,y)=\delta(\{x,y\}),\qquad \delta(S):=c\log_2 F(\Delta_S).
\]
We call $\delta(S)$ the price of sharing a bit on $S$. It is zero for a singleton.

For $\kappa=0,1$, a geodesic space is $\CAT(\kappa)$ if distances between points on the sides of any geodesic triangle are at most the corresponding distances in the comparison triangle of the same side lengths in the Euclidean plane or the unit sphere, respectively. For $\kappa=1$ only triangles of perimeter $<2\pi$ are tested. OpenAI \cite[Theorem~4.3]{O} proved that every finite Strassen metric embeds isometrically in a $\CAT(0)$ space. We disprove the converse.

\begin{theorem}\label{thm}
Some finite subset of a compact, finite-dimensional $\CAT(0)$ space is not Strassen over any field.
\end{theorem}

In a finite metric space, $z$ lies \emph{between} $x$ and $y$ if $d(x,z)+d(z,y)=d(x,y)$. A set \emph{generates} a point if one can obtain it in finitely many steps, each adjoining a point between two already present.

\begin{lemma}\label{cube}
In a finite Strassen metric, suppose $o,x_1,\ldots,x_k$ generate the corners $V$ of a Euclidean $m$-cube of circumradius $r$. Then $2r\sqrt m\le\sum_i d(o,x_i)$.
\end{lemma}

\begin{proof}
OpenAI \cite[Corollary~3.4 and Theorem~4.3]{O} showed that the realization extends to a complete $\CAT(0)$ space. The spectral prices agree on overlapping finite subsets, and a tensor's price is convex as any one index moves along a geodesic. As Alman, Micha{\l}ek and Vassilevska Williams \cite[Lemma~5.1]{A} observe, adjoining a point between two sites of $S$ preserves $\delta(S)$. Indeed, the convex function $z\mapsto\delta(S\cup\{z\})$ equals $\delta(S)$ at both endpoints by local copying and is at least $\delta(S)$ by discarding the copy. It follows that
\[
 \delta(V)\le\delta(\{o,x_1,\ldots,x_k\})\le\sum_i d(o,x_i).
\]
For the second inequality, take the product of the wires $ox_i$. At $o$, send $\bigotimes_i e_{b_i}$ to $e_b$ if all $b_i=b$, and to zero otherwise. This produces the desired diagonal.

The corners span an isometric solid cube in the extension by OpenAI's argument in \cite[\S4.4]{O}. On such a convex Euclidean patch, OpenAI \cite[proof of Lemma~2.2]{P} identifies the diagonal price with normalized mean width. Taking $V=\{\pm r/\sqrt m\}^m$ and $g\sim N(0,I_m)$ gives
\[
 \delta(V)=\sqrt{2\pi}\,\mathbb E\max_{v\in V}\langle g,v\rangle
 =\sqrt{2\pi}\,\frac{r}{\sqrt m}\sum_{j=1}^m\mathbb E|g_j|=2r\sqrt m .\qedhere
\]
\end{proof}

\newpage
\begin{proof}[Proof of Theorem~\ref{thm}]
The Euclidean cone $C(Y)$ over a metric space $Y$ collapses $\{0\}\times Y$ in $[0,\infty)\times Y$ to a tip $o$ and has metric
\[
 d_C((s,u),(t,v))^2=s^2+t^2-2st\cos\bigl(\min\{\pi,d_Y(u,v)\}\bigr).
\]
If $Y$ is $\CAT(1)$ then $C(Y)$ is $\CAT(0)$ by the cone theorem (see Bridson and Haefliger \cite[Theorem~II.3.14]{B}). A geodesic in $Y$ of length $<\pi$ spans a Euclidean sector in $C(Y)$. Points whose directions are at distance at least $\pi$ are joined through $o$.

\emph{The construction of Goodwin and Lytchak.} Goodwin~\cite{G} introduced the cone construction to exhibit a finite set with noncompact closed convex hull. Lytchak's refinement~\cite[Theorem~1.1]{L} gives an unbounded metric graph $Y$ of girth at least $2\pi$, a three-point set $A\subset Y$ and $r>0$ with
\[
 \overline B_{C(Y)}(o,r)\subseteq \conv_{C(Y)}\{(1,a):a\in A\}.
\]
Here girth is the infimum of simple cycle lengths, and bounded balls in $Y$ meet finitely many edges. The hull is obtained by iteratively adjoining segments, without taking a closure.

\emph{Our modification.} Choose $m\ge2$ with $2r\sqrt m>3$. Since $Y$ is unbounded, take $y_\varepsilon\in Y$ for $\varepsilon\in\{-1,1\}^m$ at pairwise distances at least $2\pi$. Each $(r,y_\varepsilon)$ has a finite construction by geodesic interpolation from the three unit points. Allow $o$ as an additional generator. Interpolations on segments through $o$ can then be replaced by radial ones. All remaining nonradial steps take place in sectors over graph geodesics of length $<\pi$. Retain a finite connected subgraph $G\subset Y$ containing these geodesics and all directions used, subdividing edges at the $y_\varepsilon$ if necessary.

Glue $G$ to the round unit sphere $S^{m-1}$ by identifying $y_\varepsilon$ with $\varepsilon/\sqrt m$. In the path metric the resulting space $L$ is compact and geodesic. The sphere embeds isometrically since distinct attachment points are at least $2\pi$ apart in $G$.

We claim that $L$ is $\CAT(1)$. The trace in $G$ of any closed curve of length $<2\pi$ is a forest by the girth bound. Each component meets the sphere at most once by separation. Hence any geodesic triangle of perimeter $<2\pi$ lies in a tree or in the sphere with trees attached at single points. This subspace with its intrinsic metric is $\CAT(1)$ by Reshetnyak's gluing theorem (see Alexander, Kapovitch and Petrunin \cite[Theorem~9.38]{K}). The sides remain geodesic there, and distances between their points can only decrease in $L$. The same forest argument shows that each retained geodesic of length $<\pi$ remains minimizing. A shortcut would form with it a closed walk of length $<2\pi$, yet a tree attached at most once admits no such shortcut.

Thus the sectors remain isometric and all recorded interpolations persist in $C(L)$. In $C(S^{m-1})=\R^m$ the generated points are now the cube corners $r\varepsilon/\sqrt m$. The four generators and all recorded points form a finite subset of the closed unit ball about $o$ by convexity. This $\CAT(0)$ ball is the union of a closed Euclidean ball and finitely many compact sectors, as seen by subdividing $G$ into edges of length $<\pi$. A Strassen realization of the subset over any field would give $2r\sqrt m\le3$ by Lemma~\ref{cube}, a contradiction.
\end{proof}

\end{document}